\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Graceful trees from prescribed path extensions}
\author{Akram Younso\\ \small Project director and contact person, Aky-lab\\
\small\href{mailto:AkramYounso@protonmail.com}{\texttt{AkramYounso@protonmail.com}}}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a finite tree and choose at most six of its edges. Replacing them by paths of independent positive lengths gives a graceful tree for all but finitely many length vectors. No restriction on the ratios is required. In particular, a sufficiently large subdivision of a fixed tree is graceful if all but six lengths are bounded by a fixed constant. For an arbitrary number of paths connecting a bounded central tree to bounded peripheral trees, the sufficient minimum length is linear in the spread with absolute coefficient 80. For pendant paths of a common even length we describe when a fixed insertion procedure succeeds. For any fixed number of sites, two further length conditions give eventual $\alpha$-labelings on a subcubic spine or on an ordered rooted contraction. We give the main reductions here. Detailed constructions and Lean formalizations are supplied in the accompanying archive.
\end{abstract}

A graceful labeling of a tree with $m$ edges is a bijection onto $\{0,\ldots,m\}$ inducing all differences $1,\ldots,m$. An $\alpha$-labeling also has a cut separating the labels of the two bipartition classes. All lengths below are edge counts. Every internal vertex used to make a connector belongs to the prescribed target. For path labeling inputs see Cattell \cite{cattell}, Ollis \cite[Lemma 5.5]{ollis} and Shan and Zhong \cite{shan}. In the companion leaf-extension theorem \cite{poly} the subdivided tree serves as a core and sufficiently many new leaves complete its labeling. Here all required differences must be realized within the specified paths and components.

\section{Independent lengths at six fixed edges}
\begin{theorem}
Fix a finite tree $H$ and $k\le6$ distinct edges. Replace selected edge $i$ by a path of length $s_i\ge1$, leaving every other edge unchanged. The set of vectors $(s_1,\ldots,s_k)$ producing a nongraceful tree is finite.
\end{theorem}
Equivalently, there is a threshold on the total number of inserted vertices. Indeed, each set of vectors with bounded total is finite and a finite exceptional set has bounded total. Thus merely proving the result when the shortest length tends to infinity would give a weaker conclusion.

\paragraph{A uniform consequence.}
Fix $H$ and an integer $B\ge1$. For any assignment of positive lengths to all edges of $H$, suppose at most six lengths exceed $B$. Then all sufficiently large resulting trees are graceful, uniformly in the choice of these six or fewer edges. Indeed there are only finitely many choices of the exceptional sites and of the lengths up to $B$ elsewhere. Perform the latter subdivisions first. Theorem 1 leaves a finite set for each resulting core, so their union is finite. The same argument applies to up to six pendant paths at prescribed, possibly repeated vertices by adding one initial edge for each positive path and using its full prescribed length as the replacement length.

\paragraph{Proof structure and dependencies.}
The detailed proofs of the scale reduction and lifting lemmas are part of the supplement \cite{archive}. We explain how their hypotheses interact. In a hypothetical infinite exceptional sequence take a subsequence on which each coordinate is fixed or tends to infinity. Absorb fixed coordinates into the core and use induction on the number of varying sites. Divide by the maximum length $S$ and pass to a convergent subsequence. Call the sites of positive limiting ratio major. Cutting the major paths leaves components of order $o(S)$.

If only one site is major, at most five varying sites remain on its two sides together. The smaller number is at most two, giving an eventual $\alpha$-labeling on that side by the small-pattern result of the supplement. The other side is eventually graceful by induction. A fixed side can take a bounded initial segment of the connector to obtain an $\alpha$-labeling by the pendant case of Kotzig's theorem \cite[Theorem 2.74]{superdock}. The remaining length eventually exceeds fourteen times the larger component order plus 24, as required by the prescribed-port connector lemma.

With $d\ge2$ major sites, at most four varying minor sites remain. The four-leaf-pattern result in the supplement supplies $\alpha$-labeled components, again using bounded stubs for fixed components. The lifting lemma subdivides each major group into a fixed number of pieces of nearly equal orders. A graceful quotient order places each piece in two bands. Internal intervals leave one missing difference per quotient edge. The port construction realizes these missing differences by changing piece sizes within groups, preserving each group total. The crucial point is that the number of pieces stays fixed along the subsequence, so accumulated errors from components of order $o(S)$ are still $o(S)$. The quantitative margin estimates are in the five-site and comparable-subdivision notes of \cite{archive}.

For at most five major edges the classification in the five-site note applies. With six major edges the contraction has seven vertices. The four-leaf argument covers at most four leaves. We describe the five-leaf case below. The final case is the six-star. Choose even approximating piece counts by doubling an approximation at half the target tolerance. Taking the group with smallest approximating count as the central one gives quotient lengths
\[
  2u_1-1,\quad 2u_2,\quad 2u_3,\quad 2u_4,\quad 2u_5,\quad 2u_6,
  \qquad 2\le u_1\le\cdots\le u_6 .
\]
The parity choice takes place on this quotient. Here each major group is represented by $2u_i$ pieces. Only the central group includes the common branching piece, hence the subtraction of one on its leg. The expansion must restore each original $s_i$ exactly.

For clarity, the remaining nonstar quotient with five leaves and two branching vertices has junction degrees three and four. Split its central chain. On one side use a three-arm spider with its hub at zero \cite[Theorem 3.2]{panpa}. On the other use a path with its marked hub at zero in an $\alpha$-order \cite{shan}. Extend the first side along all but the last central edge, appending a new maximum at zero and complementing at each step. Join the new zero to the marked path hub using the two-band join of the supplement. The case with just one branching vertex uses the five-leg spider result \cite{panpa}.

If $u_6\ge u_1+u_2$, join the first two legs as an even-order path with hub labeled zero. The long even sixth leg can be attached while preserving the $\alpha$-labeling, and the three remaining legs form a graceful spider with zero at its hub. Invert the two bands of the $\alpha$-piece and insert the second labeling into its gap, identifying their hubs. Here the path index is $u_1+u_2-1$ and the extension has even length strictly greater than twice that index, as required in \cite[Theorems 3.1 and 3.2]{panpa}.

If $u_6<u_1+u_2$, split the ranks into blocks with widths
\[
 a,b,c,d,e,f,f,e,d,c,b,a,\qquad
 (a,b,c,d,e,f)=(u_1,u_2,u_5,u_4,u_6,u_3).
\]
Each leg path occupies a pair of reflected blocks. Its internal differences form an interval, leaving five missing lengths equal to twice the proper nonempty suffix sums of the six widths. Cattell's endpoint theorem \cite{cattell} permits each requested endpoint. Number the blocks from zero. For hub rank $x$ in block zero, the five bridge endpoints in decreasing order of length must lie in blocks $10,8,6,4,2$. Subtracting the required lengths from the respective block boundaries gives $\ell\le x<r$, where
\begin{align*}
\ell&=\max(0,a-b,a+b-c-d,a+b+c-d-e-f,\\
&\hspace{35mm}a+b+c+d-2e-2f,a+b-2f),\\
r&=\min(a,a+b-c,a+b+c-d-e,a+b+c+d-e-2f,a+b+c-2f).
\end{align*}
Write the sorted vector as the sum of the all-ones vector with coefficient $u_1+u_2-u_6$, the vector $(0,1,1,1,1,1)$ with coefficient $u_2-u_1$, and the vectors with $i$ initial ones followed by twos with coefficients $u_{i+1}-u_i$ for $2\le i\le5$. These coefficients are nonnegative. Substitution gives $(\ell,r)=(0,1)$ on the first generator and $(0,0)$ on each other generator. Subadditivity of the maximum and superadditivity of the minimum give $\ell=0$ and $r\ge u_1+u_2-u_6>0$. Hence $x=0$ works. The resulting graceful quotient invokes the exact expansion proved in the five-site note. This argument uses the indicated parity pattern and does not require a theorem for arbitrary six-legged spiders.

\section{Many connectors with controlled spread}
\begin{theorem}
Let a central tree and each of $h\ge1$ peripheral trees have order at most $b$. Connect each peripheral tree to the center by a path between prescribed vertices, using disjoint new interiors. Central endpoints may repeat. Write $L$ for the shortest connector length and $D$ for the longest minus the shortest. There is $F(b)$ such that $L\ge80D+F(b)$ suffices for gracefulness independently of $h$.
\end{theorem}
Take one distinguished connector. Initial path segments at its central end and at all peripheral ends produce $\alpha$-labeled seeds of order at most $c=c(b)\ge b$. These segments are charged to their own connector lengths. Each remaining path and its seed or seeds form a piece of order $2w_i$, where $w_i$ may be half-integral. Then $\min_i w_i\ge L/2$ and $\Delta=\max_i w_i-\min_i w_i\le(D+2b)/2$.

Pair the nondistinguished widths from the extremes inward, reserving a median if needed. The pair sums vary by at most $\Delta$. Subtract their average and order them by choosing deviations of opposite sign to the current partial sum. The discrepancy after every complete pair is at most $\Delta$. Reversing a pair leaves its width sum unchanged and reverses its contribution to the alternating error from the two bipartition sizes. Orient the pairs successively to keep that second discrepancy bounded by $c$. This controls the positions of the blocks uniformly even as $h$ grows.

Specifically, with $E=\lceil13\Delta+3c+1\rceil$, the beginning of each required block differs by at most $E$ from the corresponding missing bridge length, in either orientation of the rank interval. The seed and path extensions in the connector proof realize the exact port offsets whenever $\min_i w_i\ge6E+25c+30$. Indeed $6E+25c+30\le39D+78b+43c+42$, which is at most $40D+130c+60$. Consequently the stated length hypothesis works with $F(b)=260c(b)+120$. Only the additive term depends on the component size.

\section{Successive insertion of equal even paths}
Fix a graceful core on $[0,n-1]$ and a cut immediately before $h$. Let $M=2b\ge2$. Assume the noncrossing differences are precisely $M,2M,\ldots,tM$, allowing $t=0$. At original vertices prescribe pendant paths of length $M$. In one insertion, give the new path vertices $M$ consecutive slots at the current cut in an $\alpha$-order and place the next cut between their two classes.

\begin{theorem}
For each path at an old rank $p$, set $x=p$ below the cut and $x=2h-1-p$ above it (including $p=h$). Let $l_0=h-(t+1)M$ and put $j=\lfloor(x-l_0)/b\rfloor$. Form one undirected edge between $j-1$ and $j$ per requested path. A sequence of the specified insertions exists exactly when this multigraph admits an Euler trail starting at zero, including the empty trail.
\end{theorem}
After $K$ insertions, the cut is at $H=h+Kb$. Write $l=H-(t'+1)M$ for the current noncrossing count $t'$. The inserted path supplies $1,\ldots,M-1$ internally. Crossing differences increase by $M$, leaving $(t'+1)M$ for the bridge. The needed local endpoint rank is $x-l$ on the low side or $M-1-(x-l)$ on the high side. The endpoint theorem for even-order $\alpha$-paths \cite{cattell} permits either prescribed rank when it lies in $[0,M-1]$. For $0\le x-l<b$ the bridge stays on its parent's side, and $l$ decreases by $b$. For $b\le x-l<2b$ the bridge crosses and $l$ increases by $b$. Thus in the state coordinate $(l-l_0)/b$ the insertion traverses exactly the assigned edge. Conversely a trail gives an order in which every requested endpoint is available.

On an $\alpha$-core, positive even multiplicity at every old vertex gives consecutive occupied bins incident to state zero, with even degree throughout. An Euler circuit therefore suffices for independently prescribed positive even counts. A failed trail test excludes only this successive insertion procedure.

\subsection*{A two-edge arm can require separated simultaneous insertions}
Here the initial graceful order can be chosen freely, and an insertion
preserves the relative order of the old vertices. Consider extending a
specified vertex $r$ by the two-edge path $rxy$. One can try inserting
$x$ and then $y$, requiring the intermediate order to be graceful, or
one can insert both at once in adjacent slots. The smallest predecessor
for which both rules fail has ten vertices.

Take the edges $AB,BC,BD,Cu,Dr$ and four further leaves at $A$.
Exhausting all $10!$ permutations gives 1,152 graceful orders of the
named vertices. Across them there are 384 graceful first insertions
at $r$, none of which permits a graceful second insertion at $x$.
No initial order permits a joint insertion in adjacent slots.
Exactly 144 initial orders permit a joint insertion in separated slots.
For the minimality check, generate all smaller trees by adding a leaf
at every vertex, identifying isomorphic rooted trees by their sorted
tuples of child types. Generate graceful orders by choosing one edge
of each length on the ranks and retaining connected choices. For each
rooted type test the two rules until one succeeds. All 486 rooted types
on one through nine vertices have such a witness.

For any $t\ge1$ leaves at $A$, the following orders work. Give $A,B,C,D,u,r$ and one leaf ranks $(0,6,2,4,3,1,5)$, with
the other leaves at successive ranks from 7. Open final slots 4 and 6
for $y$ and $x$ respectively. The displayed old ranks become
$(0,8,2,5,3,1,7)$. Their six edges have lengths $8,6,3,1,4,7$,
and the arm supplies 5 and 2. All further leaves supply their own
ranks from 9 on. Only the case $t=4$ is needed for the obstruction.

A cut in an order is regular if opening a slot there leaves distinct
lengths on the old edges. Precisely the crossing lengths must form a
suffix: a collision occurs exactly when length $d$ crosses and $d+1$
does not. After a successful one-slot insertion the old lengths remain
in their original increasing order. Any regular cut in the new order
therefore projects to a regular cut in the predecessor, by restricting
its suffix to the old edges. Iteration shows why a sequence of successful
one-slot insertions cannot open an originally irregular gap.

\paragraph{Four candidate locations for short arms.}
For an order on $0,\ldots,n-1$, $n\ge3$, the following tests decide
all insertions of $rxy$ whose two new ranks differ by one or two.
For adjacent slots $h,h+1$, the old length-one edge must cross gap
$h$, fixing the gap uniquely. The old noncrossing lengths must be
$2,4,\ldots,2t$ for some $t\ge0$. The bridge must then have length
$B=2t+2$. Test whether the shifted rank of $r$ is distance $B$ from
either new slot. These conditions are sufficient as well as necessary.

For slots $h,h+2$, the intervening old vertex $v$ has old rank $h$.
It cannot meet the old length-one edge, which would acquire length two.
It must be an endpoint or the midpoint of the length-two edge, since
otherwise that edge retains length two. These give three candidate
vertices. Let $I$ count edges lying entirely below or entirely above
$v$, and $e$ be its degree. The bridge length is forced to be
\[
 B=2I+e+1.
\]
Indeed the old lengths gain respectively zero, one, or two according
as their edges lie on one side, meet $v$, or cross from below to above.
Their total gain is $2(n-1)-2I-e$, whereas the two new lengths must
complete a total gain of $2n+1$.

Write these gains in increasing order of old edge length as a word.
The exact condition is one initial 0, followed by a concatenation of
blocks 1 and 20 with $B-3$ entries in total, followed by only 2s.
To prove this, the only possible inversions of shifted old lengths
come from adjacent blocks 20. Replacing each by 11 swaps its two
outputs into increasing order. With holes 2 and $B$, the sorted
shifts must be 0, then $B-3$ ones, then twos. Reversing any of those
swaps proves sufficiency. The first symbol is zero because a
length-one edge avoiding $v$ cannot straddle it, so $B>2$.
The same reasoning with only gains zero or two proves the adjacent
criterion above, whose holes are 1 and $B$.

Finally the old parent rank $p$ must be one of
\[
 h-B,\quad h-(B-2),\quad h+(B-2),\quad h+B.
\]
These are the solutions for either choice of the new intermediate
vertex, accounting for the shift of old ranks above $h$. Discard
ranks outside the old order. The word and bridge tests give a complete
decision procedure at the four candidate locations. This counts slot
locations, rather than four possible parents overall.

\section[Two regions of subdivision lengths]{Two regions of subdivision lengths admitting $\alpha$-labelings}
Fix a tree $H$ and a nonempty set $F$ of its edges. Contract each
component of $H-F$ to a vertex, obtaining a tree $K$. Write $L_e$ for
the prescribed replacement length of $e\in F$. The number of sites
is fixed for each conclusion, but can be chosen arbitrarily large.

\begin{theorem}
Suppose $K$ is subcubic and has a leaf-to-leaf spine with each remaining
edge a single pendant arm. In spine order the arm lengths first weakly
decrease and then weakly increase. At each junction both incident spine
edges are at least as long as its arm. Among vectors satisfying these
conditions only finitely many fail to give an $\alpha$-labeling.
\end{theorem}

\begin{theorem}
Root any $K$, split its root branches into two sides, and fix an order
on the edges of each side with ancestors first. Let $O(e)$ consist of
the earlier edges of that side outside the ancestral path to $e$.
For each fixed $\eta>0$, only finitely many vectors satisfying
\[
 L_e\ge(1+\eta)\sum_{j\in O(e)}L_j\qquad(e\in F)
\]
fail to give an $\alpha$-labeling.
\end{theorem}

\paragraph{Joining path pieces.}
Index each bipartition class separately from zero. Replacing the second
class's indices $i$ by $n-1-i$ shows that an $\alpha$-order on $n$
vertices is equivalent to edge sums $0,\ldots,n-2$. Put consecutive
pieces in consecutive intervals in each class. Appending a piece to
a tree of order $S$ leaves just the bridge sum $S-1$ to realize.
It is realized exactly when the old port's deficit (its distance from
the last index of its class) equals the new port's local index.

On a path of order $n$, the sum of all edge sums equals twice the sum
of its vertex indices less the two endpoint indices. Consequently
the endpoint indices sum to $\lceil n/2\rceil-1$, for both parities.
An incoming endpoint index therefore equals the deficit at the opposite
tip. By \href{https://doi.org/10.1016/j.disc.2007.03.046}{Cattell's
endpoint theorem}, each endpoint index in the range is available,
apart from the possible midpoint when $n>1$ is $1$ modulo four.
If both links use the same endpoint, a path of $d$ edges instead sends
an input $x$ to the deficit $\lfloor d/2\rfloor-x$.

\paragraph{Constructing the two quotients.}
For positive limiting relative lengths $\lambda_e$, choose large
even piece counts $k_e$ approximating $D\lambda_e$ with fixed small
absolute error. The quotient uses $k_e$ edges per connector except
one central connector which uses $k_e-1$. Its vertices partition
into paths of even order $k_e$, so any $\alpha$-order has midpoint cut.

For the spine theorem let $h_i$ be half the limiting length of arm $i$.
At an index minimizing $h_i$ choose an entry strictly between zero and
$h_i$. Propagate $x_{i+1}=h_i-x_i$ forwards and backwards. Moving
away from the minimum, the $h_i$ weakly increase, so both indices at
each junction are strictly between zero and $h_i$. Each transmitted
index is also strictly below half the length of its connecting spine
segment, by the incident-edge hypothesis. These strict inequalities
hold on an open interval of starting values. In the integer quotient
make each junction and its arm one piece and use the interior vertices
of each intervening spine segment as a path piece. The exterior pieces
omit only their junction. Multiplication by $D$, rounding the lengths,
and using the integer floor in the reflection change each propagated
index by a bounded amount for this fixed pattern. A closed subinterval
of the open interval therefore gives linearly many admissible integer
starts as $D$ grows. Each piece excludes at most one for the endpoint
midpoint exception, since every index has slope $1$ or $-1$ in the
initial choice. This gives the chain of required bridges. With no
junction the quotient is simply a path.

For the ordered theorem write $a_e=k_e/2$. Positive relative lengths
give $\lambda_e>\sum_{j\in O(e)}\lambda_j$, also when the sum is zero.
Thus the approximants may be chosen with $a_e>\sum_{j\in O(e)}a_j$.
Choose the first edge $c$ of a nonempty side as central and call that
side right. Its packet includes the root. Every other packet excludes
its parent endpoint, giving two classes of width $a_e$ in every packet.
Start with proximal index zero on $c$. Append right packets at the
ends of both index lists, matching the parent's deficit. A packet
transmits this deficit to its distal tip, and each later addition
increases old deficits by its width. Thus the required index is
$\sum_{j\in O(e)}a_j$ within the branch of $c$, and one less in other
right branches since the initial root deficit was $a_c-1$.
Prepend left packets at the beginnings of the two lists instead.
Reversing both lists interchanges index and deficit, and the root
index is still zero when prepending begins. The required deficit is
now exactly $\sum_{j\in O(e)}a_j$. All required indices fit the even
paths. This construction works for arbitrary positive integer widths
satisfying the strict inequalities, including small widths.

\paragraph{Restoring the target lengths.}
In a putative infinite exceptional sequence, pass to a subsequence so
that bounded coordinates are constant and the others diverge. Contract
bounded edges into the host. Among diverging edges normalize by the
largest length and take limits. Contracting edges of zero limit gives
the major tree. A surviving positive arm has both neighboring spine
edges positive, keeping its junction distinct. The remaining arms form
a subsequence of a valley. Cutting the major edges leaves minor
components whose junctions still have both guards, extending an end
of their spine to a leaf if necessary. For the ordered theorem, edge
contractions and restrictions to rooted components preserve ancestry
among surviving edges. Inherited side orders only drop nonnegative
summands. The same arguments apply to the initial bounded coordinates.

Induct on the number of sites. Each varying minor component thus has
an $\alpha$-labeling eventually. A fixed component uses a bounded
stub of an incident major connector to obtain an $\alpha$-seed by the
one-edge theorem. The compound-piece assembly used in Section~1 applies
with these seeds of sublinear order and the even counts chosen above.
Specifically, simultaneous approximation at half tolerance followed
by doubling allows arbitrarily large fixed $D$. The size corrections
and port margins depend on the fixed number of major edges, and the
single-edge quotient is covered by the same construction. The assembly
restores every prescribed length. Internal edges cross its central
block cut, and each bridge crosses it because its two quotient labels
straddle the midpoint. The assembled target is therefore $\alpha$,
contradicting the exceptional sequence. The detailed margin estimates
are in the five-site proof and the midpoint-cut argument in the
four-leaf-pattern proof.

\section{Verification guide}
The immutable supplement \cite{archive} contains the full proofs and code. Under \texttt{proofs/}, the six-arm parity note supplies the quotient, the four-leaf and five-site notes handle the induction, and the finite reduction note gives the block corrections. The star, even-packet, valley-spine and ordered-branch notes treat Theorems 2--5. In \texttt{lean/ExactPath/}, the graph statements can be located in the following modules.
\begin{center}\small
\begin{tabular}{cl}
Theorem & Lean module or declaration family\\\hline
1 & \texttt{OrdinarySixSites} (positive lengths)\\
2 & \texttt{ManyConnectorTheorem}\\
3 & \texttt{EvenInsertionHistory} (complete histories)\\
4 & \texttt{ValleyPatternTheorem}\\
5 & \texttt{OrderedAsymptoticTheorem}
\end{tabular}
\end{center}
For example, the positive-length threshold in the first module quantifies over functions on the original edge set with value one off the selected sites. Its size parameter is $\sum_e(L_e-1)$, the actual number of inserted vertices. The proof gives existence without a numerical cutoff. The supplementary scripts check finite examples separately from the Lean proofs.

\paragraph{Project and research support.}
Akram Younso directed the project and serves as contact. AI agents developed the arguments and verification code. Codex prepared and checked the manuscript. We welcome support from AI laboratories for model access and computing time to extend the proofs and their formal verification.

\noindent{\small Manuscript and TeX source licensed under \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.}
\end{document}